\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1.13in]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Incommensurable hyperbolic five-manifolds with the same length spectrum},pdfauthor={Xuyang Peng}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\HH}{\mathbb H}
\newcommand{\Af}{\mathbb A_f}
\newcommand{\A}{\mathbb A}
\newcommand{\OO}{\mathcal O}
\newcommand{\hyp}{\mathbf H^5}
\newcommand{\nrd}{\operatorname{nrd}}
\newcommand{\trd}{\operatorname{trd}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Int}{\operatorname{Int}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Len}{\operatorname{Len}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheoremstyle{main}{8pt}{8pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{main}
\newtheorem{mainthm}{Theorem}

\numberwithin{equation}{section}
\title{Incommensurable hyperbolic five-manifolds\\with the same length spectrum}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct arbitrarily large families of pairwise incommensurable closed real hyperbolic five-manifolds with identical length spectra, including multiplicities. This answers a question of Reid. The lattices are representation equivalent. A single matching of primitive geodesics preserves spin holonomy and the cycle types of their lifts at every product of local congruence levels. The matching acts on congruence conjugacy classes by inversion at the primes where the local Brauer invariants differ. We compute the obstruction to matching by norm-one conjugators using the exterior square representation and global reciprocity for quadratic fields.
For arbitrary degree-$d$ congruence covers on the two sides, the lower asymptotic fraction of primitive geodesics that can be matched is at least $1/d$. The bound is sharp for each $d$ as the base pair varies. For each prime $p\ge17$ we give examples in which every topological isomorphism of congruence completions pairs a fixed cyclic $p$-cover with a cover on the other side such that a proportion $1-1/p$ of primitive geodesics on each cover have lengths absent on the other.
\end{abstract}

\section{Introduction}

Does the length spectrum of a closed hyperbolic manifold determine its commensurability class? Reid asks this in \cite[Question~2.1]{Reid}, and the finite-volume version appears as Problem~3.17 of \emph{K3} \cite[p.~143]{K3}. Commensurability means the existence of a common finite Riemannian cover. The length spectrum lists closed geodesics with multiplicities, including iterates. We take sectional curvature $-1$ throughout.

\begin{mainthm}\label{thm:A}
For every positive integer $m$ there are $m$ pairwise incommensurable closed connected oriented arithmetic real hyperbolic five-manifolds with the same length spectrum. Their primitive geodesics can be matched preserving length and normal holonomy. The lattices admit lifts to $\Spin(5,1)$ with unitarily equivalent right regular representations. In particular the manifolds are Laplace isospectral.
\end{mainthm}

Dimension five matters here. Prasad and Rapinchuk \cite[Example~6.5]{PR} constructed arbitrarily large families in this dimension with the same set of rational multiples of lengths. They used the real form $\SL_2(\HH)$ of $\SL_4$, where $\HH$ denotes Hamilton's quaternions. The arithmetic groups come from degree-four division algebras with the same maximal subfields. Transporting a torus between two such groups carries an arithmetic subgroup to one commensurable with the target subgroup. Passing to powers then gives the rational relation on lengths. Leininger, McReynolds, Neumann and Reid singled out these commensurability classes as candidates for exact equivalence \cite[discussion following Question~6.2]{LMNR}. Theorem~\ref{thm:A} also answers their question about the underlying eigenvalue, length and primitive length sets. The questions restricted to surfaces and three-manifolds lie outside our argument. For incommensurable three-manifolds sharing long finite initial segments see Futer and Millichap \cite{FM}.

There is a short proof of the length assertion, given in Sections~\ref{sec:algebras} and~\ref{sec:short}. We count conjugacy classes separately for each reduced polynomial. At a finite prime where the Brauer invariant changes, a coset modulo maximal-order units is just an integer. To use this observation globally one must identify the groups acting on all the local coset spaces at once. A noncentral element generates a field of degree two or four. Even in degree two the field kills the difference of the two Brauer classes. In particular the quaternion centralizers of the quadratic elements agree. In the quaternionic construction in \cite[Example~6.5]{PR} a fifth finite place has invariant $1/2$. We arrange the sum of the invariants using only quarters of either sign at the finite ramified places. All these local algebras are then division algebras, so the integer description works at each of them. The count includes singular elements and requires no passage to powers.

\subsection{Congruence data}

We count oriented geodesics up to change of starting point. To record the \emph{spin class} of a geodesic we take the conjugacy class of the corresponding lattice element in $G=\Spin(5,1)$, using the specified lift. This class determines the translation length and the spin lift of the rotation around the axis. In particular it determines the parallel transport on the oriented normal space up to conjugacy. The two orientations are distinct, since a deck transformation reversing the axis would fix a point. Forgetting orientation therefore gives the usual unoriented length multiplicities.

For each base lattice $\Gamma$ constructed below, the closure of its lift at the finite places is a product $K=\prod_v K_v$ of compact open norm-one groups. We call this its \emph{congruence completion}. For an open subgroup $U\le K$, write $M(U)$ for the connected cover associated to $\Gamma\cap U$. Its degree is $[K:U]$. A geodesic represented by $\gamma$ has a label $[\gamma]_K$, its conjugacy class in $K$. This is the monodromy information in all finite congruence quotients. The action on $K/U$ records the cycles of the sheets. A \emph{product level} is a product of open subgroups of the $K_v$, equal to $K_v$ almost everywhere. Such levels are cofinal among the open subgroups of $K$.

\begin{mainthm}\label{thm:B}
The family in Theorem~\ref{thm:A} can be chosen with identifications of all congruence completions with a single $K$, and one matching of oriented primitive geodesics across the family, with the following properties.
\begin{enumerate}
\item The spin classes agree. For each pair of members there is a finite set $T$ of primes such that, writing $K=K_+\times K_-$ with $K_-=\prod_{v\in T}K_v$, the labels of matched geodesics are
\begin{equation}\label{eq:tau}
 [(a,b)]_K\quad\text{and}\quad[\tau(a,b)]_K,\qquad \tau(a,b)=(a,b^{-1}).
\end{equation}
\item The cycle types agree simultaneously for every product level. For a pair they agree for every $U_+\times U_-$ with $U_\pm$ open in $K_\pm$. All finite abelian congruence covers correspond under the isomorphism of abelianizations induced by \eqref{eq:tau}, preserving deck labels.
\item Let $\rho_\pm$ be continuous finite-dimensional unitary representations of $K_\pm$. The right actions of $G$ twisted on the two sides by
\[
 \rho_+\boxtimes\rho_-\qquad\text{and}\qquad
 \rho_+\boxtimes\rho_-^\vee
\]
are unitarily equivalent. All corresponding covers in part~2 are representation equivalent and have equal primitive and complete length spectra with normal holonomy.
\end{enumerate}
\end{mainthm}

Here $T$ is precisely the set where the local division algebras differ. An anti-isomorphism between opposite algebras transports the reduced polynomial. Composing it with inversion gives a group isomorphism. The difference between these two operations explains \eqref{eq:tau}. In particular the map on labels commutes with powers, although it need not be a group homomorphism.

The main difficulty in proving Theorem~\ref{thm:B} is the reduced norm of a conjugator. The short proof uses a compact subgroup of the multiplicative group with full unit norm. Specifying a conjugacy class in $K$ removes that freedom. The obstruction lives in an idelic norm quotient. We reduce it to quadratic subfields, use the exterior square of the defining four-dimensional representation to calculate each local symbol, and obtain cancellation over $T$. Finally we compare the stabilizers that occur after correcting the norm. This gives actual counts for every label, even at arbitrary nonnormal levels at division primes.

\subsection{How much can covers differ?}

Write $\mathcal P_X(R)$ for the oriented primitive geodesics on $X$ of length at most $R$, and $\Len(X)$ for the set of all lengths, including iterates. Let $I_{X,Y}(R)$ be the largest number of disjoint pairs between $\mathcal P_X(R)$ and $\mathcal P_Y(R)$ with the same spin class, using the induced lifts.

\begin{mainthm}\label{thm:C}
For two members of the family of Theorem~\ref{thm:B}, take arbitrary connected congruence covers $X,Y$ of the same degree $d$. Then
\begin{equation}\label{eq:bound}
 \liminf_{R\to\infty}\frac{I_{X,Y}(R)}{|\mathcal P_X(R)|}\ \ge\ \frac1d.
\end{equation}
For every $d\ge2$ there are examples attaining this bound. In fact one can arrange, in both directions,
\begin{equation}\label{eq:sharp}
 \lim_{R\to\infty}
 \frac{\#\{c\in\mathcal P_X(R):\ell(c)\notin\Len(Y)\}}{|\mathcal P_X(R)|}
 =1-\frac1d.
\end{equation}
\end{mainthm}

For the description of splitting by permutation characters see \cite[Sections~5.1--5.2]{Kelmer}. Here the two bases are incommensurable. After dualizing at the places in $T$, the trivial constituent of a tensor product of permutation characters gives the bound. There is a stronger form of sharpness. It asks whether the matching of abelian quotients in Theorem~\ref{thm:B} can come from a group isomorphism of the full congruence completions.

\begin{mainthm}\label{thm:D}
The family in Theorem~\ref{thm:B} can be chosen so that for each ordered pair of distinct members $M_i,M_j$ there is an open normal subgroup $U\le K_i$ of prime index $p$ such that for \emph{every} topological group isomorphism $\Psi:K_i\to K_j$ the covers
\[
 X=M_i(U),\qquad Y=M_j(\Psi(U))
\]
satisfy \eqref{eq:sharp} in both directions with $d=p$. For a pair one can prescribe any prime $p\ge17$.
\end{mainthm}

The subgroups in Theorem~\ref{thm:D} couple two primes. At one, the division algebra forces a sign change. At the other, an asymmetric congruence condition forces the positive sign. To detect this using scalar lengths we show that for a density-one family of primitive geodesics, a length determines the reduced polynomial up to replacing the element by its inverse.

\subsection{Related work}

Lubotzky, Samuels and Vishne \cite[Theorems~1 and~3]{LSV} constructed incommensurable isospectral locally symmetric spaces by comparing inner forms of a projective linear group away from the ramification set. Their distinguished archimedean group is split over the local field. Here the real algebra $M_2(\HH)$ is a matrix algebra over a nonsplit division algebra. At the special levels of Section~\ref{sec:short} one can also obtain representation equivalence by combining the method of \cite{LSV} with the general Jacquet--Langlands correspondence of Badulescu and Renard \cite{BR}. We explain this consequence in Remark~\ref{rem:JL}. Our argument works directly with conjugacy classes and keeps track of the individual norm-one lattices. Bhagwat, Pisolkar and Rajan \cite[remark preceding the section on elementwise conjugacy]{BPR} asked about representation equivalence in the exceptional cases of Prasad and Rapinchuk. The construction here gives such examples in the real hyperbolic case of type $A_3$. This is an inner form, a type already represented by \cite{LSV} in the broader construction problem of \cite[Problem~10.7]{Generic}.

Two announced results are particularly relevant. Rajan, reporting joint work with Varma \cite{RV}, announced incommensurable isospectral locally symmetric spaces and a result on adelic conjugation for $\SL_1(D)$ under additional hypotheses. His earlier paper \cite{Rajan} treats quaternion algebras. Ren, reporting joint work with Rapinchuk \cite{RR}, announced a direct trace formula comparison for examples associated to split real $\SL_n$. The abstracts do not specify a comparison of individual congruence labels as in \eqref{eq:tau}. We give the full argument for the quaternionic real form, including the local norm computation.

Linowitz \cite{Lin} constructs towers by varying orders in one quaternion algebra. In Theorem~\ref{thm:B}, all product levels are compared at once across different commensurability classes. For twisted spectral comparisons for manifolds covering a common orbifold see Cornelissen and Peyerimhoff \cite{CP}. In our setting there is no common finite cover, and the change of twist is prescribed separately at each finite place.

\section{The lattices and their centralizers}\label{sec:algebras}

\subsection{Division algebras}

Choose a finite set $S$ of rational primes, disjoint from $\{11\}$, with
$s=|S|\ge\max(m,4)$ divisible by four. For each $i=1,\ldots,m$ distinguish a different $p_i\in S$. Let $D_i$ be the central division algebra over $\Q$ with local invariants
\[
 \operatorname{inv}_v D_i=
 \begin{cases}
 1/2&v=\infty,\\
 -1/4&v=p_i,\\
 1/4&v\in S\setminus\{p_i\},\\
 0&\text{otherwise}.
 \end{cases}
\]
The sum is $s/4$ in $\Q/\Z$. The Albert--Brauer--Hasse--Noether theorem and the index formula over number fields give existence, uniqueness and degree four. We use the standard facts on central simple algebras and maximal orders in \cite{Reiner,GS}. The invariant lists are distinct even up to overall negation. At every $p\in S$ the completion $D_{i,p}$ is division. The real algebra is $M_2(\HH)$.

Write $G_i=\GL_1(D_i)$, $H_i=\SL_1(D_i)$, and $n=\nrd_{D_i/\Q}$, with the algebra understood. Fix real identifications and maximal orders $\OO_i$. At split finite places take coordinates carrying the completed orders to $M_4(\Z_p)$. We use compact opens
\[
 K_i=\prod_p K_{i,p}\ \subset H_i(\Af)
\]
with $K_{i,p}\subset\OO_{i,p}^{\times}$, equal to the full norm-one units almost everywhere, and $K_{i,11}\subset 1+11M_4(\Z_{11})$. Changing the local orders at finitely many places is allowed. Put $\Gamma_i=H_i(\Q)\cap K_i$.

\begin{lemma}\label{lem:lattice}
The groups $\Gamma_i$ are torsion-free cocompact lattices in $G=\SL_2(\HH)$ with dense image in $K_i$. For $g\in G_i(\Af)$ the coset $gK_i$ contains a rational element of $G_i$ if and only if $n(g)$ is a diagonally embedded positive rational number.
\end{lemma}

\begin{proof}
Each $H_i$ is an absolutely almost simple simply connected form of $\SL_4$. It is $\Q$-anisotropic, since a nontrivial split torus would give a proper rational parabolic and hence nontrivial rational unipotents, impossible in a division algebra. The arithmetic lattice theorem and compactness criterion give cocompactness \cite[Chapter~5]{Morris}. The condition at 11 excludes torsion by the matrix logarithm. Strong approximation away from infinity \cite[Theorem~7.12]{PlR} applies because $H_i(\R)$ is noncompact, so $H_i(\Q)$ is dense in $H_i(\Af)$. This also proves the density assertion for the open subgroup $K_i$.

At the real place the reduced norm is positive on invertible elements. The Hasse--Schilling--Maass theorem \cite[Theorem~33.15]{Reiner} gives $n(G_i(\Q))=\Q_{>0}^{\times}$. If $n(g)$ belongs to this group choose $a\in G_i(\Q)$ of that norm. The open coset $a^{-1}gK_i$ in $H_i(\Af)$ contains a rational point. Necessity follows by taking norms.
\end{proof}

\subsection{Geometry and incommensurability}

On the six-dimensional real space of quaternionic Hermitian matrices put
\[
 X=\begin{pmatrix}a&z\\\bar z&b\end{pmatrix},
 \qquad Q(X)=ab-|z|^2.
\]
The positive sheet $Q(X)=1$ is the hyperboloid $\hyp$. The action $X\mapsto gXg^*$ scales $Q$ by $n(g)$, as one checks on diagonal matrices, elementary shears and coordinate interchange. Here $*$ is conjugate transpose. The norm-one group is connected and simply connected by polar decomposition and simple connectivity of $\mathrm{Sp}(2)$ (use $\mathrm{Sp}(1)\to\mathrm{Sp}(2)\to S^7$). The kernel of the action is $\{\pm I\}$, since a kernel element fixes $I$ and commutes with every Hermitian matrix. The image is $\SO_0(5,1)$ by dimension. This realizes $G$ as $\Spin(5,1)$.

By Lemma~\ref{lem:lattice} the projection is injective on $\Gamma_i$ and the quotient $M_i=\Gamma_i\backslash\hyp$ is a closed oriented manifold. Each nonidentity element is loxodromic. Its centralizer in $\Gamma_i$ is infinite cyclic. Indeed a commuting element preserves the ordered endpoints of the axis, and the stabilizer of these endpoints in $G$ is a product of a translation group and a compact spin group. The translation image of the lattice centralizer is discrete, with trivial kernel by torsion freeness. This also explains how the $G$-class records the length and the rotation in the spin group normal to the oriented axis.

\begin{proposition}\label{prop:incomm}
No two distinct $M_i$ have a common finite Riemannian cover, even allowing orientation reversal.
\end{proposition}

\begin{proof}
For any finite-index subgroup $\Lambda\le\Gamma_i$, its rational span inside $M_2(\HH)$ is exactly $D_i$. By Borel density \cite[Section~4.5]{Morris}, its real span contains $G$. This span is an algebra, and subtracting $I$ from upper and lower unipotents gives all off-diagonal entries. Products give the diagonal ones. Thus the rational span contains sixteen real-linearly independent elements and is contained in the sixteen-dimensional rational algebra $D_i$.

A common finite cover would conjugate finite-index subgroups of the projected lattices by a hyperbolic isometry. Lifting introduces only signs, which do not alter the rational span. Besides the connected group it suffices to consider $X\mapsto X^{-1}$ on the sheet. This map negates the five spatial coordinates and induces $g\mapsto(g^*)^{-1}$. Inversion permutes a subgroup, so the two rational spans would be isomorphic or anti-isomorphic. Both possibilities contradict the invariant lists.
\end{proof}

\subsection{Transport of the centralizer}

Fix two indices, denoted 1 and 2. Write $T\subset S$ for the primes where the two invariants differ. Our arguments use only that the finite nonzero invariants are quarters of either sign with the same support, and that $|T|$ is even.

\begin{lemma}\label{lem:central}
Let $1\ne x_1\in\Gamma_1$. The field $F=\Q[x_1]$ has degree $e=2$ or $4$. It embeds in $D_2$, and for any such embedding there is an $F$-isomorphism
\[
 B_1=C_{D_1}(F)\ \simeq\ B_2=C_{D_2}(F).
\]
Each is a central division algebra over $F$ of degree $4/e$. Under this identification the two reduced norms on the centralizer agree, with value
\begin{equation}\label{eq:norm}
 n(b)=N_{F/\Q}(\nrd_{B_i/F}b).
\end{equation}
\end{lemma}

\begin{proof}
The minimal polynomial $f$ is irreducible by the division property. The reduced characteristic polynomial is $f^{4/e}$, since all its roots satisfy $f$ and have equal multiplicities by rationality. A rational scalar of norm one is $\pm1$, and $-1$ is excluded by the level. This proves the degree assertion.

By the double centralizer theorem $D_1\otimes F\simeq M_e(B_1)$, and $B_1$ is division as a subalgebra of $D_1$. At $p\in S$ the algebra $F\otimes\Q_p$ embeds in a division algebra. It is a field of degree $e$. Restriction multiplies the local Brauer invariant by this degree. At the primes in $T$ the difference is $1/2$, killed by $e$. At every other place the invariants already agree. Hence
\[
 D_2\otimes F\simeq D_1\otimes F\simeq M_e(B_1).
\]
A simple right module for this algebra has $F$-dimension $e(4/e)^2$, thus $\Q$-dimension sixteen. As a right $D_2$-module it has rank one. The central $F$-action embeds $F$ in its $D_2$-endomorphism algebra $D_2$. Applying the double centralizer theorem again identifies $B_2$ with $B_1$. Formula~\eqref{eq:norm} follows by taking determinants on the $e$ eigenspaces after splitting.
\end{proof}

Write $x_2$ for the image of the generator of $F$ and $B$ for the common algebra. We view $B^\times$ as a group over $\Q$ by restriction of scalars. The two elements are conjugate in the real group $G$. Indeed their complexifications are semisimple with the same characteristic polynomial. The real linear equations for an intertwiner have a complex solution of nonzero reduced norm, so that norm is a nonzero polynomial on the real solution space. A real invertible solution exists, and a positive scalar normalizes its norm to one.

\begin{lemma}\label{lem:split}
At each split finite prime $p$ there is an intertwiner $u_p\in\GL_4(\Q_p)$ between the two realizations of the entire identified algebra $B\otimes\Q_p$. We may take $u_p\in\GL_4(\Z_p)$ almost everywhere.
\end{lemma}

\begin{proof}
Write $F\otimes\Q_p=\prod_{w\mid p}F_w$ and $h=4/e$. A faithful module on $\Q_p^4$ decomposes into nonzero summands over $F_w$, each of dimension at least $h$ over $F_w$ by scalar extension. Since $\sum_{w\mid p}h[F_w:\Q_p]=4$, equality holds throughout. Each algebra component therefore acts as the full $M_h(F_w)$ and the module is unique up to isomorphism.

Fix a maximal $\OO_F$-order of $B$. Both standard lattices are stable under it almost everywhere, by clearing denominators. Locally at such places the order is a product of matrix orders $M_h(\OO_{F_w})$ in suitable bases. On each component a stable lattice is the sum of the images of the diagonal matrix units. These are rank-one lattices over the discrete valuation ring, identified by the other matrix units. Choosing a generator in the first summand gives an integral intertwiner.
\end{proof}

\section{A short count for the length spectrum}\label{sec:short}

We first forget the finite labels. Take full norm-one units except at 11, where we take the first principal subgroup. Enlarge $K_i$ to a subgroup $L_i\subset G_i(\Af)$ of maximal-order units, unrestricted except that the reduction at 11 must have the form
$\operatorname{diag}(a,1,1,1)$ for $a\in\F_{11}^\times$.
Then $G_i(\Q)\cap L_i=\Gamma_i$, since a positive rational number that is a unit everywhere finite equals one. Moreover
\begin{equation}\label{eq:one}
 G_i(\Af)=G_i(\Q)L_i .
\end{equation}
In fact $n(L_i)=\prod_p\Z_p^\times$ by diagonal matrices at split primes and norms of units from maximal unramified subfields at division primes. Given a finite adele, divide its norm by the positive rational number having the same finite valuations, then remove the resulting unit idele by right multiplication in $L_i$. Lemma~\ref{lem:lattice} gives \eqref{eq:one}.

For the polynomial $f$ and elements of Lemma~\ref{lem:central} form
\[
 \mathcal X_i=\{gL_i\in G_i(\Af)/L_i:g^{-1}x_i g\in L_i\}.
\]
By \eqref{eq:one} every coset has a rational representative $q$. Sending it to $q^{-1}x_i q$ gives a bijection
\begin{equation}\label{eq:coset}
 B^\times(\Q)\backslash\mathcal X_i
 \ \longleftrightarrow\
 \{\text{$\Gamma_i$-classes of elements with minimal polynomial $f$}\}.
\end{equation}
Indeed changing the rational representative on the right amounts to multiplication by $\Gamma_i$, and equality of the resulting elements amounts to left multiplication by the centralizer. Surjectivity is Skolem--Noether for the two embeddings of $\Q[t]/(f)$.

We match the local factors of $\mathcal X_i$ equivariantly for $B^\times(\Q)$. At a split prime use $gL_{1,p}\mapsto u_p g L_{2,p}$ in the common matrix coordinates of Lemma~\ref{lem:split}. The conjugated matrices agree exactly, including at 11. At a division prime every conjugate of $x_i$ is a unit of the unique maximal order, so the local set is the full quotient
\[
 D_{i,p}^\times/\OO_{i,p}^\times\xrightarrow{\ \sim\ }\Z,\qquad
 g\longmapsto v_p(n(g)).
\]
Here we use the normalized valuation of a local division algebra \cite{Reiner}. Match equal integers. Equation~\eqref{eq:norm} identifies the translation actions. By integrality almost everywhere the product gives a bijection of the restricted products, hence of \eqref{eq:coset}. The argument is symmetric in the two sides.

Nonidentity lattice conjugacy classes correspond to oriented periodic geodesics, including powers. The count just proved preserves their $G$-classes. There are finitely many classes of bounded length, since one may move a point of the axis into a compact fundamental set and apply properness. Each orbit is a unique positive iterate of a primitive one. Subtracting the contributions of proper powers in increasing order of length proves equality of primitive counts with spin classes. This proves the geometric assertions of Theorem~\ref{thm:A}. Laplace isospectrality follows already from \cite[Theorem~2]{Kelmer}. We prove representation equivalence in Section~\ref{sec:effects}.

\begin{remark}[Automorphic comparison at the special level]\label{rem:JL}
We spell out the extent to which representation equivalence in Theorem~\ref{thm:A} also follows from the transfer method of \cite{LSV}. With $L_i$ as above, \eqref{eq:one} gives
\[
 G_i(\Q)\backslash G_i(\A)/(\R_{>0}L_i)\simeq\Gamma_i\backslash G,
\]
where $\R_{>0}$ consists of real central scalars. Indeed $G_i(\R)=\R_{>0}\times G$ and $G_i(\Q)\cap L_i=\Gamma_i$. The adelic quotient modulo these real scalars is compact by anisotropy modulo the center and compactness of the idele class group modulo positive real scalars. Its spectrum is discrete, and we may decompose by central characters trivial on $\R_{>0}$.

By \cite[Theorems~1.3--1.4 and~18.1]{BR} the discrete representations on each inner form correspond with multiplicity one to the compatible discrete representations of $\GL_4(\A)$, including residual ones. Compatibility at a nonsplit place means nonvanishing of the character somewhere on the matching regular set. The local character relation preserves central characters, by scaling a matching pair with nonzero character. The archimedean groups are identical and at $p\in S$ the matching set on the split side is always the regular set with irreducible quartic characteristic polynomial. Indeed every quartic extension splits the local division algebra and embeds as a maximal subfield. Thus compatibility is independent of $i$.

At $p\in S$ an irreducible unitary representation with maximal-order unit invariants factors through the valuation quotient $\Z$, since the units are normal. Its character is $\lambda(v_p(n(\cdot)))$ for a unitary character $\lambda$ of $\Z$. On the other inner form the local character relation gives this same character up to sign on regular elements. The local representations are finite dimensional by smoothness and compactness modulo the center. Regular elements are dense, so the character identity extends by continuity to the entire group. At the identity it forces the positive sign and dimension one. This proves equality of the unit-invariant dimensions in both directions. All split levels coincide and the real transfers coincide. Taking $L_i$-invariants gives the asserted equivalence. The separate comparison below retains labels inside the norm-one groups, including at the division places where this argument took full unit invariants.
\end{remark}

\section{A normalization for all finite labels}\label{sec:norm}

We now work at arbitrary product levels as in Section~\ref{sec:algebras}. Even for the levels of Section~\ref{sec:short}, the cosets modulo $L_i$ lose some of the conjugacy information in $K_i$. We must work modulo $K_i$ itself. Lemma~\ref{lem:lattice} then imposes a global norm condition.

At each place $v$, choose an algebra isomorphism $\theta_v:D_{1,v}\to D_{2,v}$ for $v\notin T$ and an algebra anti-isomorphism for $v\in T$. These exist by the local invariants. Write
\[
 \epsilon_v=\begin{cases}1&v\notin T,\\-1&v\in T,\end{cases}
 \qquad \phi_v(x)=\theta_v(x)^{\epsilon_v}.
\]
The $\phi_v$ are group isomorphisms. The label we seek for $x_1$ on the second side is the conjugacy class of $(\theta_p(x_1))_p$. Thus the algebra comparisons, including their inner conjugations, have to be chosen once for all $x_1$. This section makes the choice and solves the norm condition.

\subsection{The exterior square}

Let $A$ be the quaternion division algebra over $\Q$ with Brauer class $2[D_i]$, independent of $i$. Its ramification set is $S$. Denote quaternion conjugation on $A$ by a bar. We use right $A$-spaces and forms linear in the second argument.

\begin{lemma}\label{lem:exterior}
For each $i$ there is a right $A$-space $V_i$ of rank three with a nondegenerate skew-Hermitian form $h_i$ and a representation $R_i:G_i\to\GL_A(V_i)$ satisfying
\[
 h_i(R_i(g)v,R_i(g)w)=n(g)h_i(v,w).
\]
Over a splitting field the representation in the degree-six matrix algebra $\End_A(V_i)$ is the exterior square of the defining representation. Write $\mathrm{d}R_i$ for its differential restricted to $\Lie H_i$. After scaling the forms by rational constants one can choose the $\theta_v$ and $A_v$-linear isometries $P_v:V_{1,v}\to V_{2,v}$ such that
\begin{equation}\label{eq:intertwine}
 P_v \mathrm{d}R_1(X)P_v^{-1}=\epsilon_v \mathrm{d}R_2(\theta_v X)
 \qquad(\trd X=0).
\end{equation}
The $\theta_v$ preserve the specified maximal orders almost everywhere. The choices can be made compatibly for the entire family.
\end{lemma}

\begin{proof}
Over a Galois splitting field $k$ take $W=\bigwedge^2 k^4$ with symmetric pairing given by wedge product in a fixed volume coordinate. Lift the projective descent cocycle of $D_i$ to matrices $g_\sigma\in\GL_4(k)$. If $g_\sigma\,\sigma(g_\eta)=c_{\sigma,\eta}g_{\sigma\eta}$, the exterior squares have scalar factor set $c_{\sigma,\eta}^2$. Thus $\End(W)$ descends by conjugation to a central simple algebra of degree six and class $2[D_i]$, which is $\End_A(V_i)$ for $V_i=A^3$. This is the factor-set description of the Brauer group \cite{GS}. Conjugation equivariance of exterior square gives the representation with values in the units of this algebra.

The pairing scales by determinant, so its adjoint involution descends. In an $A$-basis this involution has the form $X\mapsto H^{-1}\bar X^t H$ by Skolem--Noether applied after composing with conjugate transpose. Squaring shows $\bar H^t=\pm H$. Quaternion conjugation over a splitting field is adjoint to an alternating pairing, so the symmetric pairing on $W$ gives the minus sign. Indeed in split coordinates conjugate transpose is adjoint to a block alternating matrix $J$, and $JH$ is symmetric exactly when $\bar H^t=-H$. The form with matrix $H$ has the required multiplier, by descent of the determinant identity.

For preliminary local choices of $\theta_v$, equation~\eqref{eq:intertwine} first gives a similarity. To see this, solve the intertwining equations in $\Hom_{A_v}(V_{1,v},V_{2,v})$. After scalar extension and the identification with six-by-six matrices, the two Lie algebra actions differ by inner conjugation or by negative transpose followed by inner conjugation on $\mathfrak{sl}_4$. The exterior square of the dual is isomorphic to the exterior square as an $\mathfrak{sl}_4$-module by the wedge pairing. Irreducibility gives a one-dimensional solution space with every nonzero solution invertible. These linear equations have the same dimension of solutions over the ground field. Pulling back $h_2$ gives a scalar multiple of $h_1$, since the two skew-adjointness identities force the operator relating the forms to commute with the Lie algebra action.

Make the choices from a reference member. At infinity change the sign of each target form if needed, then rescale the real intertwiner to make it an isometry. At finite $v$ let $\mu$ be the multiplier of the preliminary intertwiner. Replace
\[
 \theta_v\ \text{by}\ \Int(g)\theta_v,\qquad
 P_v\ \text{by}\ R_2(g)P_v,\qquad n(g)=\mu^{-1}.
\]
This is possible by surjectivity of local reduced norms. The identity \eqref{eq:intertwine} persists by equivariance.

We detail the integrality assertion. Start at almost all primes with integral matrix identifications. Fix maximal orders in $A$ and $D_i$ and bases of $V_i$. Finitely many products of $\mathrm{d}R_i(X)$ for integral trace-zero $X$ span the endomorphism algebra over $\Q$, by absolute irreducibility on the split six-dimensional space and Burnside's theorem. Away from finitely many primes these products span the full integral endomorphism order, and the form matrices are integral invertible. The preliminary $P_v$ identifies the two endomorphism orders by \eqref{eq:intertwine}. In split matrix coordinates the normalizer of a full matrix order preserves the homothety class of the standard lattice, as is seen using matrix units. Thus we can rescale $P_v$ to be integral invertible. Its multiplier is then a unit, and the correcting $g$ can be taken integral invertible. Finally the comparisons for any pair are obtained by inversion and composition from the reference member. The signs multiply, so the resulting maps still satisfy \eqref{eq:intertwine}.
\end{proof}

Use these normalized comparisons for the remainder of the paper. Transport local orders and compact opens from the reference member, using $\theta_p$ on orders and $\phi_p$ on subgroups. We have $\theta_p(K_{1,p})=K_{2,p}$ as sets. At a split place we use coordinates in which $\theta_p$ is the identity.

\subsection{The norm of a conjugator}

Take $x_1,x_2,F,B$ as in Lemma~\ref{lem:central}. Choose $g=(g_p)\in G_2(\Af)$ such that
\begin{equation}\label{eq:local}
 g_p^{-1}x_2g_p=\theta_p(x_1).
\end{equation}
At split places we can initially take the intertwiners of Lemma~\ref{lem:split}. At division places the two embeddings of $F\otimes\Q_p$ are conjugate by Skolem--Noether, since even an anti-isomorphism restricts to a homomorphism on the field. Left multiplication by $B^\times(\Af)$ changes $n(g)$ by precisely $N_{F/\Q}\A_{F,f}^\times$ by \eqref{eq:norm} and surjectivity of the finite local reduced norms, including on units almost everywhere.

\begin{proposition}\label{prop:norm}
One can solve \eqref{eq:local} with $n(g)\in\Q_{>0}^\times$ diagonally in $\Af^\times$.
\end{proposition}

\begin{proof}
Attach the component 1 at infinity to $n(g)$. Let $F_0$ be the maximal abelian subextension of $F/\Q$. By global reciprocity and the norm limitation theorem \cite{CFT}, the kernel of the Artin map to $\Gal(F_0/\Q)$ is
\[
 \Q^\times N_{F/\Q}\A_F^\times .
\]
Triviality of the symbol therefore suffices. For totally imaginary $F$ the rational factor must be positive by the infinite component. If $F$ has a real place we can change the sign of the rational factor by a global field norm using weak approximation. We can then remove the finite idele norm by the left multiplication just described.

\smallskip
\noindent\emph{Reduction to a quadratic field.}
If $[F:\Q]=4$, the four roots of the reduced polynomial are distinct, and none are real. Indeed real eigenvalues of a quaternionic matrix have even multiplicity in its complex realization, by the commuting antilinear operator of square $-1$. Suppose this quartic field were abelian. Complex conjugation $c$ would act compatibly with every embedding. Since $x_1$ is an algebraic unit, $x_1/c(x_1)$ would be a unit all of whose conjugates have absolute value one, hence a root of unity. But
\[
 x_1\in1+11\OO_F,
\]
since $(x_1-1)/11$ belongs locally to the maximal orders everywhere finite. The 11-adic logarithm excludes any nontrivial root of unity in this subgroup. Thus $x_1=c(x_1)$, contradicting generation of $F$. It follows that $F_0$ is either $\Q$ or quadratic, including when $F$ itself is quadratic.

\smallskip
\noindent\emph{The line defined by a quadratic subfield.}
Let $E=F_0=\Q(\sqrt d)$ be quadratic and let $t_i$ be the two images of $\sqrt d$. They have reduced trace zero. Put $J_i=\mathrm{d}R_i(t_i)/2$. Over a splitting field $t_i$ has eigenvalues $\pm\sqrt d$, each twice. The differential of exterior square takes pairwise sums, so $J_i$ has eigenvalues
\[
 \sqrt d,\ -\sqrt d,\ 0,\ 0,\ 0,\ 0
\]
on the six-dimensional model. Consequently $W_i=\operatorname{im}J_i$ is an $A$-line, since an $A$-rank-one summand has split rank two. It is nondegenerate, because its orthogonal complement is $\ker J_i$ by skew-adjointness and $J_i$ is semisimple. On $W_i$ we have $J_i^2=d$.

Choosing generators of the lines identifies the restrictions of $J_i$ with two embeddings of $\sqrt d$ in $A$. By Skolem--Noether we can choose generators $v_i$ satisfying $J_i v_i=v_i u$ with the same $u\in A$ and $u^2=d$. Identifying $E$ with $\Q[u]$, we have
\[
 h_i(v_i,v_i)=c_i u,\qquad c_i\in\Q^\times .
\]
Indeed the value is nonzero and pure, and skew-adjointness gives
$\bar u h_i(v_i,v_i)+h_i(v_i,v_i)u=0$. Thus it commutes with $u$. Choose $j\in A^\times$ inducing conjugation on $E$. Then $ju=-uj$, $j^2\in\Q^\times$, and $A=(d,j^2)$ in quaternion-symbol notation.

\smallskip
\noindent\emph{The local symbols.}
Take also a real solution $g_\infty$ of \eqref{eq:local}, whose norm is positive. The polynomial relation expressing $t_i$ in terms of $x_i$, together with \eqref{eq:intertwine}, gives
\[
 (R_2(g_v)P_v) J_1=\epsilon_v J_2(R_2(g_v)P_v).
\]
Thus $R_2(g_v)P_v$ sends $v_1$ to $v_2 z_v$ for an invertible $z_v\in A_v$ satisfying $z_v u=\epsilon_v u z_v$. In the decomposition $A_v=E_v\oplus jE_v$, with $E_v=E\otimes\Q_v$, this says $z_v\in E_v^\times$ for the plus sign and $z_v\in jE_v^\times$ for the minus sign. Comparing form values gives
\[
 n(g_v)c_1u=c_2\bar z_v u z_v .
\]
Since $\bar j u j=j^2u$, we obtain
\begin{equation}\label{eq:obstruction}
 n(g_v)\equiv(c_2/c_1)(j^2)^{\mathbf 1_{v\in T}}
 \pmod {N_{E_v/\Q_v}E_v^\times}.
\end{equation}
The rational factor has trivial global symbol. At each $v\in T$, $j^2$ is a non-norm since $(d,j^2)$ is division there. Each such place contributes $-1$, and $|T|$ is even. At infinity replacing $n(g_\infty)$ by 1 does not change the symbol. This proves the claim.
\end{proof}

\section{Multiplicity for each congruence class}\label{sec:multiplicity}

We retain all the finite labels. In contrast to \eqref{eq:coset}, we must compare the stabilizers after the correction in Proposition~\ref{prop:norm}. We do this by passing to their intersection. The purpose of the level at 11 here is to ensure that all the rational stabilizers are central.

Put $y_1=x_1$ diagonally, $y_2=(\theta_p(x_1))_p$, $g_1=1$, and let $g_2=g$ be a solution from Proposition~\ref{prop:norm}. In the common centralizer put
\[
 C=\ker(n:B^\times\longrightarrow\mathbb G_m),\qquad
 Y=\{b\in B^\times(\Af):n(b)\in\Q_{>0}^\times\},\qquad
 U_i=C(\Af)\cap g_iK_i g_i^{-1}.
\]
Here and below a rational norm in the finite ideles means a diagonal one.

\begin{lemma}\label{lem:class}
The set of $\Gamma_i$-conjugacy classes with minimal polynomial $f$ and finite label $[y_i]_{K_i}$ is in bijection with
\begin{equation}\label{eq:double}
 B^\times(\Q)\backslash Y/U_i.
\end{equation}
\end{lemma}

\begin{proof}
The finite adelic conjugators $a$ for which $a^{-1}x_i a$ has the specified label are exactly $B^\times(\Af)g_i K_i$. Write a right coset as $b g_i K_i$. By Lemma~\ref{lem:lattice} it contains a rational representative if and only if $b\in Y$. Two parameters $b$ give the same right coset exactly when they differ on the right by $U_i$. Rational representatives of one coset differ by $\Gamma_i$. As in \eqref{eq:coset}, Skolem--Noether gives surjectivity and the left ambiguity is $B^\times(\Q)$. The set is finite since the polynomial fixes the length.
\end{proof}

\begin{lemma}\label{lem:stabilizers}
The subgroups $U_1,U_2$ of $C(\Af)$ have the same Haar measure and the same intersection with the center of $B^\times(\Af)$. For each $b\in Y$ the group
\[
 b^{-1}B^\times(\Q)b\cap U_i
\]
is central in $B^\times(\Af)$.
\end{lemma}

\begin{proof}
At a split place the initial intertwiner of Lemma~\ref{lem:split} identifies the two local subgroups before the norm correction. The correction conjugates one by an element of $B^\times(\Q_p)$. It fixes the center and preserves Haar measure on $C(\Q_p)$. Indeed its adjoint determinant on the full algebra is one, as is seen over a splitting field, and the action on the quotient by $\Lie C$ is trivial.

At a division place the map $b'\mapsto g_p\theta_p(b')g_p^{-1}$ on the centralizers fixes $F\otimes\Q_p$ under our identification, and carries the first local subgroup onto the second. This map or its composition with inversion is an automorphism of $C(\Q_p)$. The latter group is compact as a closed subgroup of the norm-one group of a local division algebra, so normalized Haar measure is preserved. This proves both local assertions, including for anti-isomorphisms of quaternion centralizers. The global assertion follows since the subgroups agree almost everywhere.

Now let $z\in B^\times(\Q)$ with $b^{-1}zb\in U_i$. Choose $q\in G_i(\Q)$ with $bg_iK_i=qK_i$. Then $q^{-1}zq\in\Gamma_i$ commutes with $q^{-1}x_iq$. By cyclicity of the lattice centralizer we have $z^a=x_i^k$ for integers $a>0$ and $k$. All eigenvalues of $z$ at 11 belong to $1+11\OO_{\overline{\Q}_{11}}$ because $q^{-1}zq$ does at the matrix level. Raising to the $a$th power is injective on this group by the logarithm. The number of distinct conjugates of $z$ therefore equals that of $z^a$. It follows that $\Q[z]=\Q[z^a]\subset F$, as required.
\end{proof}

\begin{proposition}\label{prop:match}
For the normalized product levels, the counts with polynomial $f$ and corresponding labels in Lemma~\ref{lem:class} agree on the two sides.
\end{proposition}

\begin{proof}
Put $U=U_1\cap U_2$. Above the class of $b$ in \eqref{eq:double} the fiber on replacing $U_i$ by $U$ is
\[
 (b^{-1}B^\times(\Q)b\cap U_i)\backslash U_i/U.
\]
The group acting on the left is central and belongs to $U$ by Lemma~\ref{lem:stabilizers}. Hence it acts trivially. The fiber size is $[U_i:U]$, independent of $b$ and equal for the two sides by the same lemma. The refined double quotient is identical for both counts, proving equality.
\end{proof}

\section{Geodesics, sheet permutations and twists}\label{sec:effects}

\begin{proof}[Proof of Theorem~\ref{thm:B}, parts 1 and 2]
Work first with all positive powers included. Proposition~\ref{prop:match} compares every label that occurs on the first side. Starting on the second side gives the reverse comparison. In the group coordinates given by $\phi_p$, the label change is precisely \eqref{eq:tau}. It preserves $G$-classes by the real conjugacy argument following Lemma~\ref{lem:central}. Since the change of labels commutes with powers, induction on length as in Section~\ref{sec:short} applies with the labels included. More explicitly, a primitive class with spin representative $s$ and finite representative $k$ contributes once at each positive power with representatives $s^r,k^r$. All terms with $r>1$ come from shorter lengths. Subtracting them determines each primitive count. Choose bijections for the primitive classes from the reference member to each other member, and extend by powers. Compatibility of the local signs makes this one matching across the family.

For $U_+\times U_-$ the sheet permutation is a product of two permutations. On the second side the second permutation is replaced, up to conjugacy, by its inverse, which has the same cycle type. A cycle of length $r$ over a primitive geodesic gives a primitive geodesic upstairs by first return to the chosen sheet. Its spin class is represented by $s^r$. This construction accounts for every primitive geodesic upstairs. Finally, on $K^{\mathrm{ab}}$ the map $\tau$ is a group automorphism, so all abelian congruence quotients correspond with their elements. This proves both assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}, part 3]
For a finite-dimensional unitary twist $\rho$ restricted to the lattice, use the right $G$-action on square-integrable sections given by functions satisfying $f(\gamma x)=\rho(\gamma)f(x)$. For $h\in C_c^\infty(G)$ write $T(h)$ for right convolution using $\int_G h(g)f(xg)\,dg$. The operator has smooth kernel on a compact quotient and is trace class. Summing the kernel over the lattice and unfolding its diagonal by conjugacy classes gives
\begin{align*}
 \tr T(h)={}&\dim(\rho)\,\vol(\Gamma\backslash G)h(1)\\
 &+\sum_{[\gamma]\ne[1]}
 \tr\rho(\gamma)\,\vol(\Gamma_\gamma\backslash G_\gamma)
 \int_{G_\gamma\backslash G}h(x^{-1}\gamma x)\,dx .
\end{align*}
Here subscripts denote centralizers. Compact support and compactness of the quotient allow the unfolding, with only finitely many contributing classes. Each $G_\gamma$ is a product of axis translations and the compact centralizer of the rotation in $\Spin(4)$. Take translation measure in metric units and give the compact factor mass one. Then $\vol(\Gamma_\gamma\backslash G_\gamma)$ equals the length of the primitive root, including when that root has nontrivial rotation.

The base manifolds have equal volumes by equality of primitive lengths, Kelmer's theorem \cite[Theorem~2]{Kelmer} on the projected torsion-free uniform lattices in $\SO_0(5,1)$, and Weyl's law. Thus the identity terms agree under a common Haar normalization. The other terms agree by the matching of part~1 and
$\tr\rho_-^\vee(b^{-1})=\tr\rho_-(b)$.

For completeness, equality of these traces implies equivalence as follows. Apply trace equality to convolution powers of $h^*\ast h$. The nonzero eigenvalues with multiplicities of $T(h)^*T(h)$ agree, since the power sums recover successively the largest eigenvalue and its multiplicity. In particular the operator norms agree. The norm closures of the two images are isomorphic $C^*$-algebras of compact operators. Corresponding projections have equal rank by approximating a projection in norm by $T(h)$ and counting singular values above $1/2$.
Here is a direct way to recover a unitary from these ranks. Denote the common algebra by $\mathcal A$ and its two realizations by $\pi_i$. For each minimal projection $e$, the space $\mathcal A e$ has scalar inner product defined by $e a^* b e=\langle ae,be\rangle e$. The map
\[
 ae\otimes v\longmapsto \pi_i(a)v,\qquad v\in\operatorname{ran}\pi_i(e),
\]
is an isometry onto the closed subspace generated by this range, after completion. Two minimal projections $e,f$ generate orthogonal subspaces if $e\mathcal A f=0$, and the same subspace otherwise, since in the latter case a nonzero element of $e\mathcal A f$ rescales to a partial isometry between them. These subspaces span densely. Indeed each positive compact element is a norm limit of sums of its nonzero spectral projections with coefficients, and each such projection splits into minimal ones in its finite-dimensional corner. The two representations are nondegenerate, so equality of the ranks yields a unitary intertwiner on the orthogonal sum. It intertwines the group actions by translation of test functions and an approximate identity.

For corresponding covers, apply the same untwisted argument upstairs. Their volumes agree by equality of indices, and part~2 gives the requisite primitive spin classes. This proves part~3 and completes Theorem~\ref{thm:A} as well.
\end{proof}

\begin{remark}
The levels of Section~\ref{sec:short} can be used in Theorem~\ref{thm:B} even with previously specified maximal orders. Two systems of local maximal orders are conjugate by a finite adele. Equation~\eqref{eq:one} with full maximal-order units replaces this adele by a rational conjugator, which also carries the principal level at 11 to the principal level. Scaling at infinity gives a spin isometry. For example one can take the two rows of quarter invariants $(+,+,+,-)$ and $(+,+,-,+)$ at $2,3,5,7$, with real invariant $1/2$.
\end{remark}

\section{Overlap in arbitrary congruence covers}\label{sec:overlap}

\subsection{Counting finite labels}

We need a weak form of equidistribution in a finite quotient. It follows from the ordinary prime geodesic theorem by counting lifts. Write $P(R)=\Li(e^{4R})$. For every connected closed oriented hyperbolic five-manifold $Z$ the prime geodesic theorem gives
\begin{equation}\label{eq:pgt}
 |\mathcal P_Z(R)|\sim P(R)
\end{equation}
for oriented primitive geodesics, with the same leading term for every connected finite cover. See, for instance, the formulation in \cite[Introduction]{Kelmer}.

\begin{lemma}\label{lem:density}
Let $\pi_1 Z\twoheadrightarrow Q$ be a finite quotient. Let $f$ be a function on $Q$ whose value at $k$ depends only on the conjugacy class of the cyclic subgroup generated by $k$. Then
\[
 \lim_{R\to\infty}\frac1{|\mathcal P_Z(R)|}
 \sum_{c\in\mathcal P_Z(R)} f(k_c)
 =\frac1{|Q|}\sum_{k\in Q} f(k),
\]
where $k_c$ is any representative of the image class.
\end{lemma}

\begin{proof}
For each cyclic subgroup $C\le Q$ take the number of fixed points of $k$ on $Q/C$. The sum on geodesics counts degree-one lifts to the cover for $C$. All other primitive geodesics upstairs come from cycles of length at least two over primitive orbits of length at most $R/2$. There are at most $[Q:C]\,|\mathcal P_Z(R/2)|$ of these. By \eqref{eq:pgt} the limiting average is one, the uniform average by transitivity. These functions span the space in question. Index their rows by conjugacy classes of cyclic subgroups and evaluate them on generators of the same list. A nonzero entry requires containment up to conjugation, so the matrix is triangular by order with diagonal $|N_Q(C):C|$.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:C}]
Write $X=M_i(U)$, $Y=M_j(V)$ in common coordinates. The two sheet actions factor through a common finite product quotient $Q=Q_+\times Q_-$ of $K_+\times K_-$. Indeed the kernels are open and contain a product of open normal subgroups of the factors. Denote the fixed-point counts by $\chi_U,\chi_V$. Over a matched pair of primitive geodesics with labels $k,\tau k$ in $Q$, pair the degree-one lifts. The number available is
\[
 \min\{\chi_U(k),\chi_V(\tau k)\}
 \ \ge\ \frac1d\chi_U(k)\chi_V(\tau k).
\]
These pairs preserve spin class. The numerator on the right is constant on conjugates and on generators of a fixed cyclic subgroup since $\tau$ preserves conjugacy and commutes with powers.

Its uniform mean is at least one. Indeed $\chi_V\circ\tau$ is a character. In the irreducible decomposition of the permutation representation, replace every $\sigma_+\boxtimes\sigma_-$ by $\sigma_+\boxtimes\sigma_-^\vee$. The resulting representation and the one with character $\chi_U$ each contain a trivial constituent. So does their tensor product. Lemma~\ref{lem:density} on the first base and \eqref{eq:pgt} on the base and its cover now give \eqref{eq:bound}.
\end{proof}

\subsection{Recognizing a polynomial from a length}

To show sharpness we must exclude coincidences of scalar lengths even between geodesics with different rotations. The following two lemmas allow us to do this outside a set of density zero.

\begin{lemma}\label{lem:generic}
In every connected congruence cover of any of the manifolds constructed in Section~\ref{sec:algebras}, the proportion of oriented primitive geodesics up to length $R$ whose degree-four reduced characteristic polynomial has Galois group $S_4$ tends to one.
\end{lemma}

\begin{proof}
At any finite list of sufficiently good split primes $l$ the image of the covering lattice is the whole $\prod_l\SL_4(\F_l)$. This follows from density in the open level, which contains all the local factors outside a finite set. The polynomial is integral because the elements are integral at all finite primes. Consider squarefree reductions of factorization type $(4)$ and $(3,1)$. Each condition on a matrix is invariant under changing the generator of its cyclic subgroup. Indeed coprime powering is a bijection on the group generated by the eigenvalues, preserving Frobenius orbits and eigenvalue multiplicities.

Both types occur with proportions bounded away from zero as $l$ grows. For $(4)$ use multiplication on $\F_{l^4}$ by elements of the norm-one torus of order $a=(l^4-1)/(l-1)$. At most $l^2$ elements have smaller degree. A full-degree element has centralizer of size $a$ in $\SL_4(\F_l)$ and at most four elements of the torus in its conjugacy class. Indeed the commuting endomorphisms are the multiplication algebra, and the characteristic polynomial determines the Frobenius orbit. The proportion is at least $(a-l^2)/(4a)$. For $(3,1)$ use multiplication by $z\in\F_{l^3}^\times$ and by $N(z)^{-1}$ on an additional line. For $z$ of degree three the commuting algebra is $\F_{l^3}\times\F_l$, so the norm-one centralizer has size $b=l^3-1$. The same count gives at least $(b-l)/(3b)$.

For any fixed list the limiting frequency of avoiding one type at every prime on it is the product of the local avoidance probabilities by Lemma~\ref{lem:density}. Using arbitrarily long lists bounds the upper density of polynomials missing either type everywhere by zero. Finding both types forces a 4-cycle and a 3-cycle in the Galois group by the Frobenius factorization criterion. The only such subgroup of $S_4$ is $S_4$, since an index-two subgroup would be $A_4$.
\end{proof}

\begin{lemma}\label{lem:recover}
Suppose $x$ is a lattice element with reduced polynomial of Galois group $S_4$. If a lattice element $y$ on either side has the same length, its reduced characteristic polynomial is that of $x$ or of $x^{-1}$.
\end{lemma}

\begin{proof}
Write $a_1,\ldots,a_4$ for the roots for $x$. Their product is one. The six pair products $a_i a_j$, $i<j$, are distinct. Equality for pairs sharing an index is impossible. Equality for complementary pairs would give the rational value $\pm1$, hence the same value for every pair by transitivity.

One of these products is $e^{\ell(x)}$. Indeed after moving the two endpoints to the standard ordered pair of light rays, the element is quaternionic diagonal with entry norms $r,r^{-1}$, $r>1$. It acts on the rays with factors $r^2,r^{-2}$ in the Hermitian matrix model, giving $\ell(x)=2\log r$. The two complex roots for the expanding quaternionic entry have product $r^2$.

It follows that $e^{\ell(x)}$ has degree six and its conjugates exhaust the pair products. The polynomial of pair products for $y$ is rational of degree six and has this same root. Hence the two multisets coincide. The indices can be reconstructed up to complementation. In fact identify the products with the edges of a tetrahedron. Opposite edges correspond exactly to reciprocal values. The group preserving opposite pairs has order $2^3\cdot 3!=48$ and contains all vertex permutations and complementation. The latter exchanges stars with triangles and so doubles the vertex permutation group. Complementing all edges amounts to inverting all four roots. After these choices, equality of corresponding products forces the four ratios of roots to be a common sign. The negative sign is excluded at 11, where all roots on both sides reduce to 1.
\end{proof}

\begin{proof}[Sharpness in Theorem~\ref{thm:C}]
We choose the base levels as a function of $d$. Fix $d\ge2$ and two additional split primes $l_1,l_2$ congruent to 1 modulo $d$, distinct from 11. At each of these primes take as base level the inverse image of the cyclic subgroup generated by
\[
 \operatorname{diag}(u_l,u_l^{-1},1,1),
 \qquad u_l\in\F_l^\times\text{ of order }d .
\]
Take $X$ on one side imposing trivial reduction at $l_1$, and $Y$ on the other imposing trivial reduction at $l_2$. Both have degree $d$. On $X$ the second reduction is still onto the cyclic group, so its identity has frequency $1/d$ by Lemma~\ref{lem:density}. An orbit trivial at both primes has a match by Theorem~\ref{thm:B} on the bases, extended to positive powers. For any orbit with nontrivial second reduction and $S_4$ polynomial, the length is absent on $Y$ by Lemma~\ref{lem:recover}. An eigenvalue differs from 1 at $l_2$ even after inverting all roots. Lemma~\ref{lem:generic} now proves \eqref{eq:sharp}, and the same argument applies in reverse. This also forces the ratio in \eqref{eq:bound} to converge to $1/d$.
\end{proof}

\section{A cyclic cover detected by every isomorphism}\label{sec:rigid}

In the preceding examples the two covers were chosen independently. We now force the mismatch under every isomorphism of the congruence completions. We first describe how to read a local algebra comparison from such an isomorphism.

\begin{lemma}\label{lem:lie}
For a topological group isomorphism $\Psi:K_i\to K_j$ and a finite prime $v$ there exist a sign $\delta_v$, a $\Q_v$-algebra isomorphism $\beta_v:D_{i,v}\to D_{j,v}$ if $\delta_v=1$ or anti-isomorphism if $\delta_v=-1$, and scalars $\xi_v(k)\in\Q_v^\times$ of fourth power one such that
\begin{equation}\label{eq:sign}
 \Psi(k)_v=\xi_v(k)\,\beta_v(k_v)^{\delta_v}\qquad(k\in K_i).
\end{equation}
\end{lemma}

\begin{proof}
The image at $v$ of the product away from $v$ is finite. Choose an open torsion-free pro-$v$ subgroup of the target factor, for example a sufficiently deep principal subgroup. By continuity it contains the images of all but finitely many factors. The image of each such factor is trivial, since it is virtually pro-$l$ for $l\ne v$, and hence has finite image in a pro-$v$ group. The finite-support elements are dense in the product of the omitted factors. Each of the finitely many remaining factors away from $v$ has finite image by the same argument applied on an open subgroup.

It follows that the local restriction $K_{i,v}\to K_{j,v}$ has open image. Its differential is a Lie algebra isomorphism over $\Q_v$. Here is the argument in exponential coordinates \cite{Schneider}. Choose a sufficiently small basis $X_1,\dots,X_{15}$ of the source Lie algebra, and denote the local restriction by $f$. For $s\in\Z_v$ we have
\[
 f(\exp(sX_a))=\exp(s\log f(\exp X_a))
\]
by continuity from integer powers. The ordered products of the $\exp(s_a X_a)$ give analytic coordinates near the identity by the inverse function theorem, hence $f$ is analytic. The same identity along each sufficiently small $X$, differentiated at zero, gives $f(\exp X)=\exp(df(X))$. Small open subgroups have open image, since their images are compact of finite index in the open image of the full factor. Thus $df$ is onto, and the dimensions agree.

Over an algebraic closure every automorphism of $\mathfrak{sl}_4$ is inner or inner composed with negative transpose. This follows also by pulling back the defining module, since the only irreducibles of dimension four are the defining module and its dual by the highest weight dimension formula. Accordingly extend the differential or its negative on trace-zero elements by the identity on scalars. The resulting linear map is multiplicative or anti-multiplicative after scalar extension, hence over $\Q_v$. This gives $\beta_v$. Conjugation by an arbitrary $k\in K_i$ on the $v$-factor intertwines under the differential with conjugation by $\Psi(k)_v$. The kernel of the adjoint action in $H_j(\Q_v)$ consists of scalars of fourth power one. This gives \eqref{eq:sign}.
\end{proof}

\subsection{A split place with a forced sign}

Take $S$ as in Section~\ref{sec:algebras} with all $p\in S$ at least 17. Put $P=\prod_{p\in S}p$. Choose a prime $q\equiv1\pmod P$ and $t\in\Z_q^\times$ of exact order $P$. In the normalized split coordinates put
\[
 w=(0,1,3,-4),\qquad D=\operatorname{diag}(t^{w_1},\ldots,t^{w_4}).
\]
The entries of $D$ are distinct. Let $N$ consist of matrices in $\SL_4(\Z_q)$ congruent to $I$ modulo $q$ whose $(1,2)$ entry is zero modulo $q^2$. Use the level and quotient
\begin{equation}\label{eq:q}
 K_q=N\rtimes\langle D\rangle,\qquad
 r_q:K_q\to\Z/P\Z,\qquad nD^r\mapsto r.
\end{equation}
The additional condition on the entry is additive on the first congruence quotient and invariant under $D$.

\begin{lemma}\label{lem:positive}
For this common level at $q$, every $\Psi$ in Lemma~\ref{lem:lie} preserves $r_q$.
\end{lemma}

\begin{proof}
At $q$ the scalar in \eqref{eq:sign} is trivial. The characteristic roots of the output and of the algebraic factor reduce to $P$th roots of unity, since isomorphisms and anti-isomorphisms preserve the reduced polynomial and inversion inverts the roots. Thus the scalar reduces to both a fourth and a $P$th root. Since $P$ is odd and $q>2$, the scalar equals 1. The local algebraic map therefore normalizes $K_q$.

Suppose the sign is negative. The map has the form $x\mapsto g x^{-t}g^{-1}$, where $x^{-t}$ denotes inverse transpose. It preserves $N$, the largest normal pro-$q$ subgroup of $K_q$, and acts on the quotient by a unit $c$ modulo $P$. Comparing the reductions of characteristic roots at $D$ gives
\[
 \{-w_a:1\le a\le4\}=\{c w_a:1\le a\le4\}\pmod P .
\]
The sums of squares and cubes are $26$ and $-36$, both units modulo $P$. Thus $c^2=1$ and $c^3=-1$, whence $c=-1$.

Now $gD^{-1}g^{-1}\in ND^{-1}$ and the subgroup it generates is a complement to $N$. By Schur--Zassenhaus it is conjugate by an element of $N$ to $\langle D\rangle$. Here one may work modulo the principal subgroups of depth at least two and use compactness of $N$ to obtain a single conjugator. The quotient fixes the choice of generator, so after multiplying $g$ on the left by an element of $N$ it commutes with $D$. Hence $g$ is diagonal.

For $a\ne b$, the least allowed valuation $d_{ab}$ of a nonzero $x$ with $I+xE_{ab}\in N$ is 1 except for $d_{12}=2$. Normalization by inverse transpose followed by diagonal conjugation requires
\[
 d_{ab}=d_{ba}+v_q(g_{aa})-v_q(g_{bb}).
\]
Summing around the directed triangle $1,2,3,1$ would make its sum equal to that of the reverse triangle. The sums are 4 and 3. Thus the sign is positive, and the same comparison of power sums with $w$ in place of $-w$ gives $c=1$.
\end{proof}

\subsection{A division place with the other sign}

At each $p\in S$, take a trace-zero integer $X$ in the unramified degree-four subfield of the reference algebra over $\Q_p$, with
\begin{equation}\label{eq:traces}
 \trd(X^2),\ \trd(X^3)\ \in\Z_p^\times.
\end{equation}
To find its residue, consider the product of the two trace polynomials on the trace-zero hyperplane of $\F_{p^4}$ over $\F_p$. It is nonzero as a polynomial, since after splitting the algebra we can evaluate it on $w$. Its degree is five, less than $p$, so it is nonzero somewhere on the rational points. Lift that residue and subtract one fourth of the trace. Transport $X$ by the algebra maps of Section~\ref{sec:norm} to $X_i$ on each side. At this prime put
\[
 K_{i,p}=\{k\in H_i(\Q_p): k\equiv1+p r X_i
 \pmod {p^2\OO_{i,p}}\text{ for some }r\in\F_p\}.
\]
The parameter $r_{i,p}(k)=r$ is well defined and additive, and the map is onto by taking $\exp(p r X_i)$ with integral lifts of $r$. These levels correspond under $\phi_p$, since negating the whole parameter line preserves it. At 11 use the first principal subgroup and at the remaining primes take maximal-order norm-one units.

\begin{lemma}\label{lem:negative}
If the local invariants at $p$ differ, every $\Psi$ in Lemma~\ref{lem:lie} satisfies
\[
 r_{j,p}(\Psi(k)_p)=-r_{i,p}(k_p).
\]
\end{lemma}

\begin{proof}
The local sign must be negative by the different Brauer invariants. The anti-isomorphism preserves the unique maximal order, so the scalar in \eqref{eq:sign} is 1 by reduction modulo $p$. The two traces of the square and cube of $(k_p-1)/p$ reduce to $r^2\trd(X^2)$ and $r^3\trd(X^3)$. The anti-isomorphism preserves both traces, and inversion negates the first-order term. Since square and cube together determine every residue and \eqref{eq:traces} holds, the output parameter is $-r$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
For a pair $i,j$ fix a prime $p$ of differing invariants. We can prescribe it by choosing the negative quarter of the first member at this prime. Suppress the component projections and put
\[
 U=\{r_{i,p}=r_q\bmod p\}\ \le K_i .
\]
By Lemmas~\ref{lem:positive} and~\ref{lem:negative}, for every isomorphism we have
\begin{equation}\label{eq:mismatch}
 \Psi(U)=\{r_{j,p}=-r_q\bmod p\}\ \le K_j .
\end{equation}
Both subgroups are normal of index $p$. On either subgroup $r_q\bmod p$ is onto because the two component parameters are independent before imposing the equation.

Let $x\in\pi_1 X$ have $S_4$ polynomial and $r_q(x)\ne0\bmod p$. For any $y\in\Gamma_j$ of the same length, Lemma~\ref{lem:recover} gives equality of its polynomial with that of $x^e$ for $e=1$ or $-1$. At $q$, reduction of roots and comparison of the square and cube power sums of the exponents modulo $p$ give $r_q(y)=e r_q(x)\bmod p$. At $p$ the corresponding traces for $(y-1)/p$ give $r_{j,p}(y)=e r_{i,p}(x)$. These traces depend only on the polynomial. Hence $y$ cannot satisfy \eqref{eq:mismatch}. The same argument works in reverse.

If $r_q(x)=0\bmod p$, both parameters vanish modulo $p$. The matching on the bases from Theorem~\ref{thm:B}, extended to positive powers, gives the same length with both parameters zero on the other side. Finally Lemma~\ref{lem:density} gives frequency $1-1/p$ for the nonzero parameter in each covering group, and Lemma~\ref{lem:generic} removes a set of density zero. This proves \eqref{eq:sharp} in both directions.

In the coordinates just used the correspondence on abelianizations in Theorem~\ref{thm:B} sends the equation for $U$ to $r_{j,p}=r_q\bmod p$. Equation~\eqref{eq:mismatch} explains why that correspondence cannot be induced by an isomorphism of the full congruence completions.
\end{proof}


\begin{thebibliography}{99}

\bibitem{BR}
A.~I. Badulescu and D.~Renard,
Unitary dual of $\GL_n$ at archimedean places and global Jacquet--Langlands correspondence,
\arx{0905.4143}.

\bibitem{K3}
R.~\.I. Baykur, R.~C. Kirby and D.~Ruberman,
\emph{K3: A New Problem List in Low-Dimensional Topology},
Mathematical Surveys and Monographs 295, American Mathematical Society, 2026.
\href{https://bpb-us-e2.wpmucdn.com/websites.umass.edu/dist/b/22144/files/2026/04/K3-problem-list-watermarked.pdf\#page=143}{Author's preliminary version}, Problem~3.17 (A.~Reid).

\bibitem{BPR}
C.~Bhagwat, S.~Pisolkar and C.~S. Rajan,
Commensurability and representation equivalent arithmetic lattices,
\arx{1207.3891}.

\bibitem{CP}
G.~Cornelissen and N.~Peyerimhoff,
Twisted isospectrality, homological wideness and isometry,
\arx{2107.00253}.

\bibitem{FM}
D.~Futer and C.~Millichap,
Spectrally similar incommensurable 3-manifolds,
\emph{Proc. Lond. Math. Soc.} (3) \textbf{115} (2017), 411--447. \arx{1609.00748}.

\bibitem{GS}
P.~Gille and T.~Szamuely,
\emph{Central Simple Algebras and Galois Cohomology},
2nd ed., Cambridge Studies in Advanced Mathematics 165, Cambridge University Press, 2017.

\bibitem{CFT}
K.~S. Kedlaya,
\emph{Notes on Class Field Theory},
\href{https://kskedlaya.org/cft/sec_abstractcft3.html}{the norm limitation theorem} and
\href{https://kskedlaya.org/cft/}{global reciprocity}.

\bibitem{Kelmer}
D.~Kelmer,
A refinement of strong multiplicity one for spectra of hyperbolic manifolds,
\arx{1108.2977}.

\bibitem{LMNR}
C.~J. Leininger, D.~B. McReynolds, W.~D. Neumann and A.~W. Reid,
Length and eigenvalue equivalence,
\arx{math/0606343}.

\bibitem{Lin}
B.~Linowitz,
Isospectral towers of Riemannian manifolds,
\emph{New York J. Math.} \textbf{18} (2012), 451--461. \arx{1201.5147}.

\bibitem{LSV}
A.~Lubotzky, B.~Samuels and U.~Vishne,
Division algebras and noncommensurable isospectral manifolds,
\emph{Duke Math. J.} \textbf{135} (2006), 361--379. \arx{math/0501064}.

\bibitem{Morris}
D.~W. Morris, \emph{Introduction to Arithmetic Groups}, Chapters~4--5,
\arx{math/0106063}.

\bibitem{PlR}
V.~Platonov and A.~Rapinchuk,
\emph{Algebraic Groups and Number Theory},
Pure and Applied Mathematics 139, Academic Press, 1994.

\bibitem{PR}
G.~Prasad and A.~S. Rapinchuk,
Weakly commensurable arithmetic groups and isospectral locally symmetric spaces,
\emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{109} (2009), 113--184.
\href{https://doi.org/10.1007/s10240-009-0019-6}{doi:10.1007/s10240-009-0019-6}.

\bibitem{Generic}
G.~Prasad and A.~S. Rapinchuk,
Generic elements in Zariski-dense subgroups and isospectral locally symmetric spaces,
\arx{1212.1217}.

\bibitem{Rajan}
C.~S. Rajan, On isospectral arithmetical spaces, \arx{math/0409386}.

\bibitem{RV}
C.~S. Rajan,
On non-commensurable isospectral locally symmetric spaces,
joint work with S.~Varma, talk abstracts, \href{https://event.iitg.ac.in/rms2023/abs_symposia/Abstract-Number-Theory.pdf}{38th Annual Conference of the Ramanujan Mathematical Society}, Guwahati, 22 December 2023, and \href{https://www.icts.res.in/program/zdsg/talks}{ICTS}, Bengaluru, 8 January 2024.

\bibitem{Reid}
A.~W. Reid,
\href{https://www.numdam.org/article/AFST_2014_6_23_5_1103_0.pdf}{Traces, lengths, axes and commensurability},
\emph{Ann. Fac. Sci. Toulouse Math.} (6) \textbf{23} (2014), 1103--1118.

\bibitem{Reiner}
I.~Reiner, \emph{Maximal Orders}, London Mathematical Society Monographs 5, Academic Press, 1975.

\bibitem{RR}
J.~Ren,
\href{https://www.icts.res.in/program/zdsg/talks}{On the construction of noncommensurable locally symmetric spaces},
talk abstract, joint work with A.~Rapinchuk, ICTS, Bengaluru, 9 January 2024.

\bibitem{Schneider}
P.~Schneider, \emph{$p$-Adic Lie Groups}, Grundlehren der mathematischen Wissenschaften 344, Springer, 2011.

\end{thebibliography}
\end{document}